\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\sln}{\mathfrak{sl}}
\newcommand{\res}{\operatorname{res}}

\title{A Proof of the Intersection Conjecture for Traceless Matrix Invariants}
\author{Rafael Coba Bruges}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Padellaro, Ramgoolam, and Suzuki conjectured that, at finite \(N\), the
invariant polynomials in two traceless matrices are represented by the
intersection of a Young-diagram truncation of the permutation centralizer
algebra with the span of derangements. We prove that restriction of
multi-traces induces the asserted isomorphism. The proof identifies the
intersection with the orthogonal complement of the kernel of restriction
and extends to any finite number of matrices. Applied to the one-loop
operator of Padellaro, Ramgoolam, and Suzuki, the same kernel identity
gives their proposed action on the intersection.
\end{abstract}

\section{The intersection}

Padellaro, Ramgoolam, and Suzuki prove the stable case \(N\geq L\)
in Proposition~4.5 of \cite{PRS}. Their Conjecture~1 concerns the
intersection when the cutoff on Young diagrams is active. The
connection between derangements and tensor powers of the adjoint
representation also appears in work of Benkart and Doty \cite{BD}.

Let \(N\geq 1\), \(V=\C^N\), and let \(\mathbf m=(m_1,\ldots,m_k)\)
be a multidegree with \(k\geq 1\) and \(L=\sum_i m_i\). Let
\(K=S_{m_1}\times\cdots\times S_{m_k}\) permute the corresponding
blocks of tensor positions. Write
\[
A=\C[S_L]^K,\qquad
A_N=\bigoplus_{\substack{R\vdash L\\\ell(R)\leq N}} P_R A,
\]
where \(K\) acts by conjugation and \(P_R\) is the central idempotent
for the irreducible representation indexed by \(R\). Let \(D\) and
\(F\) be the subspaces of \(A\) supported on permutations with no fixed
points and with at least one fixed point, respectively. Give \(A\) the
inner product induced by the orthonormal permutation basis of
\(\C[S_L]\). Both supports are \(K\)-invariant, so \(D=F^\perp\)
inside \(A\). Set \(D_N=A_N\cap D\).

Write \(H_N=\C[\gl_N^k]^{U(N)}_{\mathbf m}\) and
\(H'_N=\C[\sln_N^k]^{SU(N)}_{\mathbf m}\) for the indicated
multihomogeneous spaces, with the groups acting by simultaneous
conjugation. For the permutation representation \(\rho\) on
\(V^{\otimes L}\), define
\[
E(\alpha)(X_1,\ldots,X_k)
=\Tr_{V^{\otimes L}}\!\left(
   \rho(\alpha)(X_1^{\otimes m_1}\otimes\cdots\otimes X_k^{\otimes m_k})
 \right).
\]
Let \(T=\res\circ E\), where \(\res\) restricts all matrices to
their traceless parts.

\begin{theorem}\label{thm:intersection}
The map \(T\) is surjective and \(D_N=(\ker T)^\perp\) in \(A\).
In particular, \(T|_{D_N}:D_N\to H'_N\) is an isomorphism.
For \(k=2\), this is Conjecture~1 of \cite{PRS}.
\end{theorem}

\begin{proof}
The first fundamental theorem for simultaneous conjugation generates the
invariant polynomials by traces of words (see \cite{Procesi}). The
\(U(N)\)-invariants agree with the \(GL_N(\C)\)-invariants because
\(U(N)\) is Zariski dense. Products of traces of the prescribed
multidegree are the evaluations of permutations in \(S_L\).
Averaging a permutation over conjugation by \(K\) preserves its
evaluation, so \(E:A\to H_N\) is surjective.

Polarization shows that the tensors
\(X_1^{\otimes m_1}\otimes\cdots\otimes X_k^{\otimes m_k}\)
span \(\operatorname{End}(V^{\otimes L})^K\) under the identification
\(\operatorname{End}(V^{\otimes L})\cong\operatorname{End}(V)^{\otimes L}\).
For \(\alpha\in A\), both \(\rho(\alpha)\) and \(\rho(\alpha)^*\)
are \(K\)-invariant. If \(E(\alpha)=0\), the trace pairing of
\(\rho(\alpha)\) with every tensor in that span vanishes. In particular,
\(\Tr(\rho(\alpha)\rho(\alpha)^*)=0\), hence \(\rho(\alpha)=0\).
The reverse implication follows from the definition of \(E\).
By Schur--Weyl duality only the summands indexed by
\(\ell(R)\leq N\) act on \(V^{\otimes L}\). Thus
\[
\ker E=\bigoplus_{\ell(R)>N}P_R A=A_N^\perp,
\]
where the last equality uses the self-adjointness of the \(P_R\).

Put \(t_i=\Tr(X_i)\) and \(X_i^0=X_i-(t_i/N)I_N\). The central
scalar subgroup of \(U(N)\) acts trivially by conjugation, so \(SU(N)\)
and \(U(N)\) have the same invariants on traceless tuples. Splitting off
the scalar coordinates \(t_i\) identifies the full invariant ring with
\(\C[\sln_N^k]^{SU(N)}[t_1,\ldots,t_k]\). In particular \(\res\)
is surjective and its kernel in multidegree \(\mathbf m\) is the
corresponding part of the ideal generated by the \(t_i\).

We have \(E(F)=\ker\res\). Indeed, a fixed position in block \(i\)
contributes the factor \(t_i\). Conversely, an element of the kernel
can be written as a sum of terms \(t_i q_i\), where \(q_i\) is
invariant of multidegree \(\mathbf m-\mathbf e_i\), and only indices with
\(m_i>0\) occur. Express each \(q_i\) as a linear combination of
multi-traces in its smaller multidegree. Inserting one fixed point in
block \(i\) multiplies each evaluation by \(t_i\). Averaging over \(K\)
preserves this evaluation and keeps the support on permutations with a
fixed point. This proves the equality, including when the ideal
component is zero.

It follows that \(\ker T=\ker E+F\), so
\[
(\ker T)^\perp=(\ker E)^\perp\cap F^\perp=A_N\cap D.
\]
Since \(T\) is surjective and \(A\) is the orthogonal direct sum of
\(\ker T\) and its complement, restriction to \(D_N\) is bijective.
\end{proof}

\section{The one-loop operator}

Take \(k=2\). Use the notation of \cite{PRS} for the permutation
one-loop operator \(H^{(1)}_{\xi=1/N}\), denoted by \(M\) below.
Write \(\Delta_U\) and \(\Delta_{SU}\) for the corresponding operators
on \(H_N\) and \(H'_N\), respectively. Let \(P_{A_N}\) and \(P_{D_N}\)
be the orthogonal projectors onto the indicated subspaces, with
respect to the inner product on \(A\) defined above.

\begin{corollary}\label{cor:one-loop}
Under the isomorphism \(T|_{D_N}\), the operator
\(P_{D_N}M|_{D_N}\) corresponds to \(\Delta_{SU}\).
This is the projected action in Conjecture~2 of \cite{PRS}.
\end{corollary}

\begin{proof}
By Corollary~2.29 of \cite{PRS},
\(E P_{A_N}M x=\Delta_U E x\) for \(x\in A_N\).
Since \(A_N^\perp=\ker E\), we have \(E P_{A_N}=E\).
The scalar-traceless decomposition in the proof of Theorem~2 of
\cite{PRS} gives
\(\res\,\Delta_U=\Delta_{SU}\,\res\): the one-loop operator acts
on the traceless coefficients and leaves the scalar variables
untouched. By Theorem~\ref{thm:intersection}, \(T P_{D_N}=T\).
Thus for \(x\in D_N\subseteq A_N\),
\[
T(P_{D_N}M x)
=T(Mx)
=\res(\Delta_U E x)
=\Delta_{SU}T(x).
\]
Bijectivity of \(T|_{D_N}\) gives the stated correspondence.
\end{proof}

\section*{Use of generative AI}

Google Gemini 4 Hydrogen, used in Google Antigravity under the supervision
of Rafael Coba Bruges, generated the original proof of the intersection
theorem and the accompanying Python verification script. OpenAI Codex
prepared the LaTeX manuscript from those materials, simplified the
trace-ideal argument, and derived the one-loop corollary from the
intersection theorem and the cited results of Padellaro, Ramgoolam,
and Suzuki.

\end{document}